\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts,mathrsfs}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Optimal universal annihilators for integer lattice fields with a torus spectral hole},pdfauthor={Mark Gladden}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}

\newcommand{\cC}{\mathcal C}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}
\newcommand{\cL}{\mathcal L}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\set}[1]{\{#1\}}
\title{Optimal universal annihilators for integer lattice fields\\with a torus spectral hole}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[
\maketitle
\begin{abstract}
We determine the smallest spatial width of a finite integer convolution filter that annihilates every bounded stationary integer field on the square lattice whose centered covariance spectrum avoids the open intrinsic angular unit ball. The least maximum coordinate width is $121$, independently of the amplitude bound $B\geq1$. All annihilators in the normalized $122\times122$ box form a complex vector space of dimension $23$ defined over $\Q$. Its integer coefficient lattice is saturated and has a unique nonzero minimum-energy filter up to sign; without fixing support translation, the minimum-energy filters of width $121$ are exactly its signed translates. We also determine a radius-dependent dimension staircase $0,11,23,27$, the maximal interval preserving the unit-hole space, and a nonsymmetric shape sandwich preserving its integer lattice. The proof separates admissible torsion curves from exceptional torsion orbits, then combines an all-order arithmetic classification with full-space interpolation and exact lattice enumeration. The resulting large coefficients quantify the cost of spatial optimality. Lean verifies common-annihilator existence and specified cyclotomic certificates; the optimality and persistence results use the analytic and exact-computational proofs given here.
\end{abstract}
\vspace{0.5em}
\begin{center}\small Exact hypotheses and proof scope are specified in Sections~\ref{sec:model} and~\ref{sec:verification}.\end{center}
\vspace{0.7em}
]

\section{Introduction}
A spectral hole is an ensemble constraint: the covariance measure assigns no mass to an open set of frequencies. For an integer-valued field it also imposes exact arithmetic restrictions on samples. We ask for a finite convolution relation that holds for \emph{every} bounded stationary integer field with the prescribed hole, and determine the spatial and coefficient costs of such a universal relation.

For the angular unit ball on the square lattice, the smallest maximum coordinate width is $121$. The entire space in the corresponding $122\times122$ box has dimension $23$, and its integer coefficient lattice has an exactly determined minimum-energy element. These conclusions hold for every amplitude bound $B\geq1$. The unit radius is measured in radians and the width is measured in the fixed lattice basis. The unit radius is a fixed arithmetic benchmark: a continuous rescaling of angles does not preserve the torus lattice. Nearby-radius and shape results describe how this exact instance persists when the hole changes.

The structural distinction is between an \emph{annihilator}, which sends the field to zero, and a \emph{periodizer}, which sends it to a strongly periodic field. A hole in two dimensions can leave continuous spectrum on rational curves. Removing those curves leaves a finite torsion spectrum, which still requires additional zeros. At the unit hole the universal periodizer has widths $(27,27)$, whereas a full annihilator needs width $121$. A stationary example in Section~\ref{sec:model} and the seven-phase test in Section~\ref{sec:ideal} make these two obstructions explicit.

\paragraph{Relation to earlier work.}
Adhikari, Ghosh, and Lebowitz relate spectral constraints on lattice fields to fluctuations and entropy under their respective hypotheses~\cite{AdhikariGhoshLebowitz}. Ghosh and Lebowitz established maximal rigidity for generalized stealthy processes: observations outside a bounded region determine the field inside it~\cite{GhoshLebowitz}. Borichev, Sodin, and Weiss proved periodicity for one-dimensional finite-alphabet stationary processes with a spectral gap. Their uniform finite-alphabet version of Helson's theorem is a principal input here~\cite[Theorems 3--4]{BSW}. Lachi\`eze-Rey's higher-dimensional periodicity theorem assumes that spectral support is contained in a simply connected subset of the torus~\cite[Theorem 7]{LachiezeRey}. Avoiding a centered ball on the two-torus does not impose that support condition.

We use the Laurent-polynomial and directional-factor methods of Kari and Szabados~\cite{KariSzabados} and Kari~\cite{KariExpansivity}. Once a common integer annihilator is known, these methods constrain the spectrum to torsion curves. McMullen's closed-set theorem for Galois flats already implies qualitative finiteness of the exceptional torsion set~\cite[Lemma 3.2 and Corollary 3.3]{McMullen}. The quantitative task here is to classify that set completely and use its exact constraints to optimize a universal filter.

\paragraph{Results and proof strategy.}
Section~\ref{sec:ideal} proves the ideal criterion for all stationary laws, including laws with continuous spectral components. Section~\ref{sec:width} then turns the criterion into a finite interpolation problem: forced factors use $61$ coordinate widths, and the first nonzero residual space uses $60$ more. The $23$-dimensional space is obtained without imposing a symmetry ansatz. Section~\ref{sec:geometry} determines its exact persistence interval and neighboring dimensions. Section~\ref{sec:energy} identifies the saturated integer lattice before minimizing the full-filter coefficient energy. The arithmetic reduction, rank witnesses, and lattice certificate are set out in the appendices; Section~\ref{sec:verification} distinguishes their evidence from the accepted partial Lean coverage.

\section{Stationary fields and finite filters}\label{sec:model}
Let $\T^2=\R^2/(2\pi\Z)^2$, identified with the unit complex torus by $\theta\mapsto z=(e^{i\theta_1},e^{i\theta_2})$. Distances are intrinsic Euclidean angular distances, and
\begin{equation}\label{eq:ball}
 B_\kappa=\set{\theta\in\T^2:\operatorname{dist}(\theta,0)<\kappa}
\end{equation}
is \emph{open}. In particular, points on its boundary are allowed in a hole-avoiding spectrum. Haar measure, when used, is normalized by $(2\pi)^{-2}$.

For $B\geq1$, let $\cC_{\kappa,B}$ consist of measurable, fully stationary fields $X:\Z^2\to\Z$ with $|X_v|\leq B$ almost surely, whose finite positive centered covariance spectral measure satisfies
\begin{equation}\label{eq:covariance}
 \operatorname{Cov}(X_0,X_h)=\int_{\T^2}z^h\,d\mu_X(z),
 \qquad \mu_X(B_\kappa)=0.
\end{equation}
Full stationarity means invariance of the joint law under all lattice translations. Neither ergodicity nor zero mean is assumed. A gap in a density alone is insufficient if singular spectral mass remains in the ball.

For $P(z)=\sum_s p_s z^s\in\C[x^{\pm1},y^{\pm1}]$, set
\begin{equation}\label{eq:filter}
 (P(T)X)_v=\sum_s p_s X_{v+s}.
\end{equation}
This uses the original integer samples, not the potentially noninteger centered samples. With $m=\E X_0$ and $\nu_X=\mu_X+|m|^2\delta_{(1,1)}$,
\begin{equation}\label{eq:energyidentity}
 \E\abs{(P(T)X)_0}^2=\int\abs{P(z)}^2\,d\nu_X(z).
\end{equation}
A universal annihilator satisfies $P(T)X_v=0$ at all sites on one probability-one event for every $X\in\cC_{\kappa,B}$. Constants belong to this class, so every such $P$ has $P(1,1)=0$.

Define the coordinate widths and their maximum by
\begin{equation}\label{eq:width}
 W_j(P)=\max_{s\in\supp P}s_j-\min_{s\in\supp P}s_j,
 \qquad W(P)=\max_j W_j(P).
\end{equation}
Widths add under multiplication of nonzero Laurent polynomials. Monomial multiplication only translates the support. The optimization is in this fixed lattice basis; it is not an optimization of support cardinality, support area, or width over unimodular changes of coordinates. Write
\begin{equation}\label{eq:optimizations}
 \begin{aligned}
 A_2(\kappa,B)&=\min\bigl\{W(P):0\ne P\in\Z[x^{\pm1},y^{\pm1}],\\[-0.25em]
 &\hphantom{{}=\min\bigl\{} P\text{ universal}\bigr\},\\
 \cV_\kappa&=\bigl\{P\in\C[x,y]:\supp P\subseteq[0,121]^2,\\[-0.25em]
 &\hphantom{{}=\bigl\{} P\text{ universal}\bigr\}.
 \end{aligned}
\end{equation}
The notation $\cV_\kappa$ suppresses $B$: the ideal theorem below makes the space independent of $B\geq1$. The fixed box is the candidate optimum studied in Section~\ref{sec:width}. Any filter of maximum width at most $121$ can be translated into it by a Laurent monomial; this normalization does not change the coefficients or their energy.

\paragraph{An elementary source with continuous spectrum.}
Let $a=(1,-1,0)$ be a cyclic word and let $(U_k)_{k\in\Z}$ be independent uniform residues modulo $3$. The field
\[
 X_{j,k}=a_{\,j+U_k\bmod3}
\]
is stationary, integer-valued, and bounded by one. Its spectrum has positive Haar density on the two circles $\theta_1=\pm2\pi/3$ and therefore avoids the unit ball. Almost surely it has no vertical period, but $(1+x+x^2)(T)X=0$. This is a simple instance of the curve laws used below. Figure~\ref{fig:torus-hole} contrasts it with a finite torsion-orbit law.

\section{The universal annihilator ideal}\label{sec:ideal}
\subsection{A common relation and the torsion divisor}
The analytic starting point has the following uniform quantifiers.
\begin{theorem}[Common integer annihilator]\label{thm:existence}
For every $\kappa>0$ there is a nonzero finite integer Laurent polynomial $H_\kappa$, with $H_\kappa(1,1)=0$, which annihilates every field in $\cC_{\kappa,B}$ for every finite $B\geq1$.
\end{theorem}
Appendix~\ref{app:existence} gives the concentration, integer-lattice, and rounding argument. In particular, it explains why small mean-square error alone would not prove the theorem. This is the general-radius existence statement covered by the accepted Lean evidence; it does not select the optimal filter constructed below.

For a primitive $v\in\Z^2$ (so $\gcd(v_1,v_2)=1$), taken modulo sign, let $z^v=x^{v_1}y^{v_2}$, and let $\Phi_m$ denote the $m$th cyclotomic polynomial. Define
\begin{equation}\label{eq:F}
 F_\kappa(z)=\prod_{\substack{v\text{ primitive}/\pm,\ m\geq2\\m\norm{v}_2\kappa\leq2\pi}}\Phi_m(z^v).
\end{equation}
Different factors are nonassociate and squarefree in the Laurent ring. A choice of the other sign of $v$ changes a factor only by a Laurent unit. The complete conjugate family $z^v=\zeta_m^u$, $(u,m)=1$, avoids $B_\kappa$ exactly when the inequality in \eqref{eq:F} holds. Also $F_\kappa(1,1)\ne0$.

Write $\zeta_m=e^{2\pi i/m}$. A torsion point has the form $(\zeta_m^a,\zeta_m^b)$; its rational Galois orbit consists of $(\zeta_m^{ua},\zeta_m^{ub})$ for all $u$ coprime to $m$. Let $\mathcal T_\kappa$ be the set of nonidentity torsion points whose entire rational Galois orbit avoids $B_\kappa$, and put
\begin{equation}\label{eq:E}
 \mathcal E_\kappa=\set{z\in\mathcal T_\kappa:F_\kappa(z)\ne0}.
\end{equation}
For a set $S$, $I(S)$ denotes its complex Laurent vanishing ideal.

\begin{theorem}[Periodizers and annihilators]\label{thm:ideal}
For $0<\kappa<\pi$ and $B\geq1$, the universal periodizer ideal and universal annihilator ideal are
\begin{align}
 \cP_{\kappa,B}&=(F_\kappa),\label{eq:perideal}\\
 \cA_{\kappa,B}&=I(\set{(1,1)}\cup\mathcal T_\kappa)
 =F_\kappa I(\set{(1,1)}\cup\mathcal E_\kappa).\label{eq:annideal}
\end{align}
Here periodization means that the output is strongly periodic: it has a common period in both coordinate directions. The period can be chosen uniformly over the class at fixed $\kappa,B$. The exceptional set $\mathcal E_\kappa$ is finite.
\end{theorem}
The proof in Appendix~\ref{app:ideal} establishes sufficiency for arbitrary stationary laws. This implication is essential: finite test laws alone give lower obstructions, whereas a universal upper bound requires a filter that works for every law in the class. The proof uses no periodic-approximation hypothesis.

Theorem~\ref{thm:existence} and the coprime-dilation argument of Kari--Szabados give a common product of directional differences. Its zero set is a finite union of rational torsion curves. On a curve that meets the hole, the uniform one-dimensional theorem of Borichev--Sodin--Weiss forces an additional period. Conjugation is applied to the resulting finite algebraic relation between integer samples, not to a spectral measure. All remaining continuous curve families are exactly the factors of $F_\kappa$. Their removal leaves a finite-period integer field; a finite Fourier transform then restricts its nonidentity atoms to $\mathcal E_\kappa$.

Necessity has a particularly useful positive test. For $m>1$, the coefficients of
\begin{equation}\label{eq:word}
 f_m(t)=\prod_{p\mid m}(1-t^{m/p})\pmod{t^m-1}
\end{equation}
form a ternary zero-mean word, with Fourier support precisely the primitive $m$th roots. Thus
\begin{equation}\label{eq:orbitlaw}
 X_{(j,k)}=f_m(U+aj+bk),\qquad U\text{ uniform on }\Z/m\Z,
\end{equation}
realizes every full orbit of a point of order $m$, when $\gcd(a,b,m)=1$. These amplitude-one laws test arbitrary \emph{complex}-coefficient filters. Independent phase words on parallel lines similarly realize continuous Haar mass on each admissible torsion-curve family. The amplitude-one tests give the same necessary constraints for every $B\geq1$; the sufficiency proof works for each finite $B$. This explains the amplitude independence of both ideals.

\begin{figure*}[t]
\centering\includegraphics[width=0.91\textwidth]{figures/torus_hole.pdf}
\caption{Two lawful unit-hole spectra, drawn from explicit stationary fields. Left: independent phase shifts of the ternary word $(1,-1,0)$ on parallel rows give continuous mass on $\theta_1=\pm2\pi/3$; the factor $\Phi_3(x)$ removes it. Right: the seven-phase word in Eq.~\eqref{eq:orbitlaw}, with $a=b=1$, has positive mass at the six displayed primitive orbit points. The universal periodizer $F$ leaves the nonzero residual in Eq.~\eqref{eq:seven}, so a full annihilator must also eliminate such torsion atoms. Dashed circles bound the open unit hole, and opposite square edges are identified. Neither zero-mean example has an atom at the origin; the general class also contains deterministic constants, which separately force $P(1,1)=0$.}\label{fig:torus-hole}
\end{figure*}

Qualitative finiteness of \eqref{eq:E} also follows directly from McMullen: the complement of $B_\kappa$ is closed; its maximal Galois flats are finite in number~\cite[Lemma 3.2 and Corollary 3.3]{McMullen}. Removing the positive-dimensional families in \eqref{eq:F} leaves finitely many zero-dimensional ones. The flat-boundary assumption in his Theorem 3.1 is \emph{not} required for the cited lemma and corollary. What remains to be established here is an explicit complete list and its consequences for filter design.

\subsection{The unit-hole spectrum}
For $\kappa=1$, the $20$ factors of $F=F_1$ are listed in Table~\ref{tab:F}. Their expansion has $664$ nonzero coefficients and coordinate widths $(27,27)$. In the normalization used below its exponent ranges are $[0,27]\times[-8,19]$.
\begin{table}[t]
\caption{All factors $\Phi_m(z^v)$ of the unit-hole periodizer $F$. A $\pm$ denotes both listed directions.}\label{tab:F}
\centering\small
\begin{tabular}{ll}
\toprule Primitive direction $v$ & Orders $m$\\\midrule
$(1,0),(0,1)$ & $2,3,4,5,6$\\
$(1,1),(1,-1)$ & $2,3,4$\\
$(1,\pm2),(2,\pm1)$ & $2$\\\bottomrule
\end{tabular}
\end{table}

An all-order arithmetic certificate gives
\begin{equation}\label{eq:E1counts}
 \begin{gathered}
 \#\mathcal E_1=21812,\qquad \#(\mathcal E_1/\Gal)=636,\\[-0.25em]
 \max_{z\in\mathcal E_1}\ord(z)=340.
 \end{gathered}
\end{equation}
The last value is attained by $(e^{2\pi i/340},e^{2\pi i57/340})$. Appendix~\ref{app:classification} explains why these are exhaustive classifications rather than order-capped scans. A product $Q_{45}$ of $45$ specified cyclotomic factors vanishes on $\mathcal E_1$ and the identity. Consequently $FQ_{45}$ is a universal width-$195$ annihilator. This wider filter remains useful as a coefficient-cost comparison in Section~\ref{sec:energy}.

The distinction between $F$ and $FQ_{45}$ is substantive. On the lawful seven-phase test $m=7,a=b=1$, filtering by $F$ gives the cyclic residual
\begin{equation}\label{eq:seven}
 (0,0,-12,12,0,0,0),
\end{equation}
so $F$ does not annihilate the class. The accepted seven-phase Lean calculation verifies this residual and its defect probability $2/7$; it does not replace the all-law proof of Theorem~\ref{thm:ideal}.

\section{Exact spatial width and the optimal space}\label{sec:width}
\begin{theorem}[Optimal unit-hole width]\label{thm:width}
For every $B\geq1$, $A_2(1,B)=121$. The normalized space $\cV_1$ has complex dimension $23$ and is defined over $\Q$. Every nonzero member has both coordinate widths equal to $121$. In particular, the lower width obstruction also holds for arbitrary complex coefficients.
\end{theorem}

The lower bound uses lawful amplitude-one test fields and exact rank obstructions. The upper bound combines an explicit rational kernel with Theorem~\ref{thm:ideal} and the complete exceptional-set classification. Thus the two sides of the optimum have different proof obligations. Table~\ref{tab:ranks} summarizes the decisive interpolation calculation.

\subsection{Divisors forced by a width restriction}
Any universal filter is divisible by $F$. If its maximum width is at most $121$, further torsion tests force the product
\begin{equation}\label{eq:D}
\begin{split}
D={}&\Phi_7(x)\Phi_7(y)\Phi_5(xy)\Phi_5(xy^{-1})\\
 &\mathord{}\times\prod_{v\in\set{(2,1),(2,-1),(1,2),(1,-2)}}\Phi_3(z^v)\\
 &\mathord{}\times\prod_{v\in\set{(3,1),(3,-1),(1,3),(1,-3)}}\Phi_2(z^v).
\end{split}
\end{equation}
This is not a universal divisor without a support restriction. To force a factor on a primitive torsion coset, one counts distinct lawful test points on that coset and compares their number with the degree of the restricted quotient. More zeros than that degree force the entire coset. Previous factors are removed before the next count. Appendix~\ref{app:ranks} gives the counts; the same argument remains valid through the radius $\delta$ in Section~\ref{sec:geometry}.

Set $G=FD$. It has coordinate widths $(61,61)$ and exponent ranges $[0,61]\times[-22,39]$. A filter in $\cV_1$ can therefore be written
\begin{equation}\label{eq:normalizedR}
 R(x,y)=x^{30}y^{52}G(x,y)H(x,y),\qquad
 \supp H\subseteq[-30,30]^2.
\end{equation}
The monomial only fixes the ordinary box $[0,121]^2$. This separates the two sources of spatial cost: the forced product $G$ uses $27+34=61$ widths, and the residual $H$ uses the remaining $60$. At width $120$, the residual would have width at most $59$ in each coordinate.

\subsection{Interpolation without a symmetry assumption}
Of the $636$ unit-hole orbits in \eqref{eq:E1counts}, $146$ remain after removing $D$-zeros. They contain $3776$ points, none with $x=\pm1$, $y=\pm1$, $x=y$, or $xy=1$. Inversions of each coordinate and coordinate exchange act freely in groups of eight, leaving $472$ such point orbits.

Write $u_1=x+x^{-1}$ and $u_2=y+y^{-1}$. Decompose the residual box into the four eigenspaces of the two coordinate reversals. For a candidate of width at most $120$, the residual box has degrees at most $(59,59)$. Each reversal sector is a nonvanishing elementary prefactor times a polynomial in $u_1,u_2$ of degrees at most $(29,29)$. An exact residual evaluation matrix has $900$ columns and rank $900$. Thus every sector vanishes, and no such filter exists.

At width $121$, the even--even sector has $961$ coordinates, while the two mixed sectors have $930$ each and the odd--odd sector has $900$. The mixed and odd sectors have full rank. In the even--even sector, including the identity condition, the rank is $938$. Its $23$-dimensional kernel consists of polynomials symmetric under $u_1\leftrightarrow u_2$. Symmetry is therefore a \emph{conclusion}, not a search restriction. Full ranks in the degree-$(29,30)$ and degree-$(30,29)$ subspaces also force both widths to attain $121$.

For clarity, a modular rank lower bound alone would only give an upper bound on kernel dimension. Here $23$ explicitly supplied rational kernel vectors, independently checked and independent over $\Q$, give the matching lower bound. The width-$120$ full-rank test was checked modulo $1009$ using cyclotomic remainders and independently modulo $1013$ using primitive-word convolution; a rank drop modulo $2$ is retained as a negative control. The radius certificates below also repeat the relevant full-space ranks at two primes. Vanishing ideals of finite point sets and interpolation provide the established computational setting~\cite{WangZhangDong}. Here the constraint rows are constructed directly by cyclotomic remainders; no numerical root evaluation or general interpolation algorithm is proposed.

\begin{table}[t]
\caption{Full-space rank certificate for the unit hole. The sectors are eigenspaces of the two coordinate reversals after division by $G$. Each listed modular rank is a lower bound on the characteristic-zero rank. The $23$ exact rational kernel vectors supply the matching dimension at width $121$.}\label{tab:ranks}
\centering\small
\begin{tabular}{llrrr}
\toprule Width & Sector & Columns & Rank & Nullity\\\midrule
$120$ & Each of four & $900$ & $900$ & $0$\\
$121$ & Even--even & $961$ & $938$ & $23$\\
$121$ & Each mixed & $930$ & $930$ & $0$\\
$121$ & Odd--odd & $900$ & $900$ & $0$\\\bottomrule
\end{tabular}
\end{table}

\section{Persistence under changes of the hole}\label{sec:geometry}
As the hole grows, the class of admissible fields shrinks and the space of universal annihilators grows. A dimension changes when an entire torsion orbit ceases to be an admissible test. The open-hole convention determines which plateau contains equality. Define the four exact radii
\begin{equation}\label{eq:radii}
\begin{aligned}
 \gamma&=\frac{2\pi\sqrt{34}}{37},&
 \alpha&=\frac{\pi\sqrt{122}}{35},\\
 \beta&=\frac{\pi\sqrt{41}}{20},&
 \delta&=\frac{25\pi}{78}.
\end{aligned}
\end{equation}
They are approximately $0.9901878722$, $0.9914292865$, $1.0058004032$, and $1.0069207223$, respectively. The exact expressions, not these decimal values, determine membership at a boundary.

\begin{theorem}[Dimension staircase]\label{thm:staircase}
For the normalized box in \eqref{eq:optimizations},
\begin{equation}\label{eq:staircase}
\dim_\C\cV_\kappa=
\begin{cases}
0,&0<\kappa\leq\gamma,\\
11,&\gamma<\kappa\leq\alpha,\\
23,&\alpha<\kappa\leq\beta,\\
27,&\beta<\kappa\leq\delta.
\end{cases}
\end{equation}
Moreover,
\begin{equation}\label{eq:persistence}
 \cV_\kappa=\cV_1\quad\Longleftrightarrow\quad\alpha<\kappa\leq\beta.
\end{equation}
For every $B\geq1$, $A_2(\kappa,B)=121$ on $(\gamma,\delta]$, and $A_2(\kappa,B)\geq122$ for $0<\kappa\leq\gamma$. Every nonzero filter in the displayed nonzero spaces has both widths $121$.
\end{theorem}

Figure~\ref{fig:staircase} shows the local radius window of the exact staircase; the zero space extends to every smaller positive radius.
\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figures/staircase.pdf}
\caption{Dimension of the universal-annihilator space in the fixed $[0,121]^2$ box. Filled points give included endpoints; open points exclude an endpoint from the higher plateau. The shaded interval has the same space $\mathcal V_1$, not merely the same dimension. The line at $\delta$ ends proved coverage and does not mark an asserted further transition. Exact radicals in Eq.~\eqref{eq:radii} determine the boundaries.}\label{fig:staircase}
\end{figure}

\begin{table}[t]
\caption{The critical radius constraints. The last column gives the dimension at a boundary and immediately above it. Equalities belong to the smaller-hole side because the spectral hole is open. The right endpoint $\delta$ is a proved coverage endpoint, not an asserted next dimension jump.}\label{tab:boundaries}
\centering\small
\begin{tabular}{lll}
\toprule Radius & Orbit $(m,a,b)$ & At / just above\\\midrule
$\gamma$ & $(37,1,8)$ & $0\to11$\\
$\alpha$ & $(70,1,11)$ & $11\to23$\\
$\beta$ & $(40,4,5),(40,5,4)$ & $23\to27$\\\bottomrule
\end{tabular}
\end{table}

Here is the proof structure. The $32$ factors of $G$ are exactly the families with $m^2\norm{v}_2^2\leq50$. They remove all allowable one-dimensional Galois flats for radii at least $0.9$. A separate all-order classification finds precisely $350$ residual Galois orbits, containing $10464$ points, avoiding $B_{0.9}$ and not killed by $G$. Their maximum order is $210$. This is a classification relative to $G$, not a redefinition of $\mathcal E_1$ relative to $F$; the two maximum orders are not in conflict.

Restricting these data by exact orbit clearance gives the necessary residual constraints throughout the interval. On $(\alpha,\beta]$, the even--even rank is $938$. Above $\beta$ through $\delta$, it is $934$, leaving $27$ dimensions. A matching dimension lower bound follows from $468$ free eight-point orbits plus the identity constraint in the $496$-dimensional exchange-symmetric space. The odd sectors still have full rank. Rationality of the constraint system supplies integer witnesses, though a saturated integer basis for this $27$-dimensional space has not been computed.

Below $\alpha$, the additional orbit $(70,1,11)$ imposes rank $12$ on the unit-hole $23$-space. The resulting $11$ exact kernel vectors satisfy every residual constraint with clearance greater than $\gamma$. At $\gamma$, adding $(37,1,8)$ gives rank $23$ on the original space and annihilates that kernel. Cyclotomic-remainder and direct word-convolution calculations independently give these ranks modulo $1009,1013,1019$. Monotonicity extends the zero conclusion to all smaller positive radii and shows that \eqref{eq:persistence} is the maximal equality interval, even outside the displayed staircase.

The lower plateau also has an expanded primitive integer witness: $14184$ nonzero coefficients, each of at most $127$ decimal digits. It is valid for every $\kappa>\gamma$ by monotonicity, but is asserted spatially optimal only through $\delta$. At $\gamma$ it fails the lawful orbit test $(37,1,8)$ with probability $36/37$. The unit-hole minimum-energy filter fails $(70,1,11)$ at $\alpha$ with probability $1$. These are exact finite-word boundary checks, not approximate spectral plots.

\begin{corollary}[Nonsymmetric shape persistence]\label{cor:shape}
Let $U\subset\T^2$ be any open set with
\begin{equation}\label{eq:shape}
 B_{124/125}\subseteq U\subseteq B_{201/200}.
\end{equation}
The universal annihilators for $\mu_X(U)=0$ in the box $[0,121]^2$ are exactly $\cV_1$. Their integer coefficient lattice and minimum width are unchanged, as is the minimum coefficient energy among width-optimal integer filters.
\end{corollary}
\begin{proof}
Both $124/125$ and $201/200$ lie strictly between $\alpha$ and $\beta$. Inclusion of holes reverses inclusion of source classes and preserves inclusion of their annihilator spaces. The two bounding spaces coincide by Theorem~\ref{thm:staircase}; hence so does the intermediate one. Taking its intersection with the integer coefficient lattice proves the integer statement.
\end{proof}
No smoothness, convexity, or symmetry of $U$ is required. This is stability of an \emph{exact zero-mass condition under changes of its set}, not a bound for a spectrum with positive mass in the hole. It also asserts equality only in the specified support box, not equality of the full unrestricted annihilator ideals.

\section{Integer coefficient costs}\label{sec:energy}
We now minimize coefficient energy \emph{within the width-optimal space}. This is a second optimization, after spatial width has been minimized. Integer scaling matters: allowing arbitrary real rescaling would make the energy infimum zero. Let
\begin{equation}\label{eq:objectives}
 E(P)=\sum_s p_s^2,\qquad
 h(P)=\max_s|p_s|,\qquad \norm{P}_1=\sum_s|p_s|
\end{equation}
for integer coefficients. The main meaning of $E(P)$ here is coefficient cost; its observation-noise interpretation is given separately below.

\begin{theorem}[Saturated lattice and energy minimum]\label{thm:energy}
The lattice $\cL_1=\cV_1\cap\Z[x,y]$ has rank $23$. In the normalization \eqref{eq:normalizedR}, exact lattice enumeration gives a unique minimum-energy nonzero filter $R_*$ up to sign. Its energy $E_*$ is the exact integer in Appendix~\ref{app:lattice}, approximately $7.69084594\times10^{44}$. The next distinct energy is $E_2\approx8.63320799\times10^{44}$. Without fixing the support translation, uniqueness is up to sign and a Laurent monomial.
\end{theorem}

The coefficient basis is not obtained merely by clearing denominators of a rational kernel basis. Write $C_0(u)=1$ and, for $j\geq1$, $C_j(u)=x^j+x^{-j}$ with $u=x+x^{-1}$. The symmetric products $C_i(u_1)C_j(u_2)+C_j(u_1)C_i(u_2)$ for $i<j$, together with the diagonal products, give $496$ integer coordinates. A supplied $23\times496$ integer matrix $V$ spans the rational kernel. Three maximal column minors have determinants with greatest common divisor one, exhibited by a B\'ezout identity. Their adjugates give an integer right inverse to $V$, proving saturation. The corresponding full filters $R_i$ have coefficient Gram matrix
\begin{equation}\label{eq:gram}
 K_{ij}=\sum_s (R_i)_s(R_j)_s.
\end{equation}
It is this metric, after multiplication by $G$, that is minimized. Minimizing the unweighted residual-coordinate norm would be a different problem.

Exact rational $LDL^{\mathsf T}$ enumeration, checked independently in reversed coordinate order, exhausts all lattice vectors through $E_2$. They find only the minimum pair and the next-energy pair. Enumeration records, including the traversal counts, are given in the companion. Appendix~\ref{app:lattice} describes the finite certificate and negative controls.

Every lattice vector is supported in the same union of $14184$ coefficient sites. Consequently
\begin{equation}\label{eq:heightbounds}
\begin{split}
 \min_{0\ne P\in\cL_1}h(P)&\geq232856140286561329374,\\
 \min_{0\ne P\in\cL_1}h(P)&\leq960404559276274526553.
\end{split}
\end{equation}
The lower bound is $\lceil\sqrt{E_*/14184}\rceil$. The upper bound comes from a separate supplied filter $R_h$; it is not an optimal-height certificate. For $R_*$,
\begin{equation}\label{eq:energyheight}
 h(R_*)=1201808163484664495676.
\end{equation}
Thus every width-optimal integer filter requires coefficients beyond signed $64$-bit range. By contrast, the width-$195$ filter $FQ_{45}$ has height $76430369300650687$, which fits in signed $64$-bit storage. This comparison concerns coefficients, not overflow safety of a convolution accumulator. The width--height tradeoff is not fully optimized. The wider witness also has much smaller coefficient energy: the exact comparison in Appendix~\ref{app:lattice} gives $E_*/E_{195}\approx1.76\times10^8$. This underscores why Theorem~\ref{thm:energy} is an optimum within the width-$121$ box.

\subsection{A limited observation-noise interpretation}
Suppose the source satisfies the exact hole condition and one observes $Y=X+\varepsilon$, where $\varepsilon$ is real mean-zero additive noise. Let $S$ be the common union of the $14184$ coefficient sites, and let $\Sigma$ be the covariance matrix indexed by $S$. Each coefficient vector $p$ is zero-padded on $S$ when needed. Since $P(T)X=0$,
\begin{equation}\label{eq:noise}
 \Var((P(T)Y)_0)=p^{\mathsf T}\Sigma p.
\end{equation}
For uncorrelated equal-variance noise this is $\sigma^2E(P)$. The quadratic-form/shortest-vector interpretation of integer-filter noise enhancement is established, for example by Ordentlich and Erez~\cite[Section IV]{OrdentlichErez}; the particular lattice here is supplied by the spectral-hole constraints.

For $\sigma^2>0$ and $0\leq\eta<1$, if $\sigma^2(1-\eta)I\preceq\Sigma\preceq\sigma^2(1+\eta)I$, then $R_*$ remains the unique minimizer up to sign in the normalized box whenever
\begin{equation}\label{eq:noisestability}
 \eta<\frac{E_2-E_*}{E_2+E_*}=0.05772843323\ldots.
\end{equation}
Indeed its variance is at most $\sigma^2(1+\eta)E_*$, whereas every other nonzero vector outside its sign pair has variance at least $\sigma^2(1-\eta)E_2$. This is a sufficient condition, not a sharp threshold. For stationary noise it also respects translations. It supplies neither a leakage-to-defect estimate for $R_*$ nor a global repair procedure. Its absolute white-noise amplification is very large.

\section{Verification, reproducibility, and limitations}\label{sec:verification}
The results have three kinds of support. Appendix~\ref{app:existence} gives the analytic common-existence and all-stationary ideal proofs. Appendices~\ref{app:classification}--\ref{app:lattice} give the finite reduction, exact interpolation, saturation, and enumeration arguments together with their machine-readable witnesses. The accepted Lean development verifies a proper subset of these statements. Lack of a Lean proof for a result is distinct from a missing mathematical argument.

The central Lean theorem~\cite{Lean4,Mathlib} verifies Theorem~\ref{thm:existence}: for each positive intrinsic angular hole radius, one nonzero zero-DC integer stencil is chosen before the probability space, fully stationary integer field, and finite amplitude bound. Annihilation holds at every site on one probability-one event. A finite positive covariance measure with the stated representation is supplied as a hypothesis. The theorem does not construct the optimal filter.

The accepted finite endpoint verifies that the specified $45$-factor $Q_{45}$ vanishes at the identity and at all unit conjugates of the $636$ listed representatives, and that $F$ is nonzero on the listed exceptional points. It does not verify completeness of the list. The all-stationary ideal theorem, global classifications, rank calculations, expanded coefficients, saturated lattice, energy optimum, and geometric persistence remain supported by the analytic and exact-computational arguments in this paper. The source-matched historical run and the current review checks are identified separately in Appendix~\ref{app:certificates}. No new Lean compilation or formal coverage is claimed.

The main open mathematical questions are minimum coefficient height, the radius diagram beyond the proved interval, and useful quantitative bounds for nonzero source leakage. The neighboring $11$- and $27$-dimensional spaces do not yet have the saturated-lattice energy optimization supplied for the $23$-space. The endpoint $\delta$ is a limit of the present coverage, not an asserted end of the width-$121$ regime. The shape result preserves an exact zero-mass condition; the observation-noise corollary concerns noise added to a source that still satisfies that condition. Neither supplies an approximate-hole theorem. A source may retain continuous spectral mass on rational curves, as the elementary example shows.

\section{Research method and contributions}
Mark Gladden directed the AbPh research effort through EQP AI and its orchestration of generation, criticism, refinement, formalization, and manuscript preparation. AI systems contributed substantively to mathematical proposals, derivations, proof drafts, literature comparison, code and exact computations, internal criticism, formalization, and writing. The supplied record does not establish that the analytic derivations were independently produced by the human author; no such attribution is made here. It also does not support a reliable total-compute figure.

Repeated internal critics, including reviews blinded to earlier evaluations, were AI-assisted controls rather than external human peer review. This revision presents the retained results through DRE11 and makes their proof joins explicit; it introduces no new theorem or scientific strengthening. The companion separates the unchanged source evidence, original publication replays, current AI review, and editorial changes. The analytic arguments outside the accepted formal scope remain appropriate targets for specialist mathematical review.

\section*{Acknowledgments and availability}
The author acknowledges the work of the researchers cited at each structural and computational input, and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. EQP AI supported the research effort.

The review companion contains editable sources, exact coefficients, code, certificates, accepted formal evidence, a claim-to-source map, the assessment, and a source/version index. The previously supplied full lineage and comparison manuscripts remain the unchanged input archive. A public release needs a versioned archive citation; the accepted Lean sources retain a historical environment configuration rather than a newly tested clean-machine build.

\clearpage
\onecolumn
\appendix
\counterwithin*{equation}{section}
\renewcommand{\theequation}{\thesection\arabic{equation}}
\section{Common existence and the all-stationary ideal}\label{app:existence}
\subsection{Small integer polynomials outside a fixed box}
Choose $0<b<a<\pi$ such that $I_a^2\subset B_\kappa$, where $I_a=(-a,a)$, and put $K_a=\T^2\setminus I_a^2$. We first prove that, for every $\varepsilon>0$, some nonzero integer polynomial $P$ has $\norm{P}_{\infty,K_a}<\varepsilon$.

A fixed-arc restriction estimate gives a constant $D_b>1$ such that every polynomial $r$ of degree at most $k$ satisfies
\begin{equation}\label{eq:arcrestriction}
 \norm{r}_{L^2(I_b)}\geq D_b^{-(k+1)}\norm{r}_{L^2(\T)}.
\end{equation}
For example, equally spaced interpolation on a smaller arc bounds the global supremum by an exponential in $k$ times the arc supremum; a polynomial derivative bound converts the arc supremum to its $L^2$ norm. All constants here are for a fixed arc. Consider the $(k+1)$-dimensional subspace
\[
 \set{((1+z)/2)^m r(z):\deg r\leq k},\qquad n=m+k.
\]
On $I_b$ the multiplier has modulus at least $\cos(b/2)^m$, whereas on $\T\setminus I_a$ it has modulus at most $\cos(a/2)^m$. Equation~\eqref{eq:arcrestriction} therefore gives an exterior/full squared-norm ratio at most
\[
 (k+1)D_b^{2(k+1)}\left(\frac{\cos(a/2)}{\cos(b/2)}\right)^{2m}.
\]
Take $k=\lfloor\eta m\rfloor$ with fixed sufficiently small $\eta>0$. Along this degree sequence the ratio is at most $e^{-cn}$, while the subspace dimension is at least $c'(n+1)$.

Let $A_n$ be the restriction Gram matrix on $I_a$ for $1,z,\ldots,z^n$. Its diagonal entries are $a/\pi$ and its off-diagonal entries are $\sin((j-k)a)/(\pi(j-k))$. It is real, with eigenvalues strictly between zero and one. The preceding subspace and the min--max principle give at least $c'(n+1)$ eigenvalues at least $1-e^{-cn}$. The exterior two-dimensional Gram matrix is
\begin{equation}\label{eq:exteriorGram}
 G_n=I-A_n\otimes A_n.
\end{equation}
Of its $D=(n+1)^2$ eigenvalues, a fixed positive proportion are at most $2e^{-cn}$; all are at most one. Hence $\log\det G_n\leq-c_1n^3$ for large $n$. Applying Minkowski's convex-body theorem in the real coefficient lattice $\Z^D$ gives a nonzero integer polynomial with
\begin{equation}\label{eq:smallL2}
 \norm{P_n}_{L^2(K_a)}\leq C\sqrt D\,e^{-c_2n}.
\end{equation}

A norm conversion is needed before rounding. On a fixed proper circular arc, the estimate in \cite[Lemma 2]{BSW} gives $\|p'\|_\infty\leq Cn^2\|p\|_\infty$ for polynomials of degree at most $n$; the angular derivative obeys the same bound. Together with the full-circle Bernstein inequality, this bounds each first derivative on either product strip forming $K_a$ by $Cn^2$ times that strip's supremum. At a point of maximum modulus, the polynomial thus remains at least half that modulus on a one-sided rectangle of area at least $c n^{-4}$. Integration gives
\begin{equation}\label{eq:supconversion}
 \norm{P_n}_{\infty,K_a}\leq C_a n^2\norm{P_n}_{L^2(K_a)}\longrightarrow0.
\end{equation}
Boundary points are covered by one-sided rectangles and continuity. This completes the small-polynomial argument without assuming that an arbitrary small $L^2$ norm is a uniform pointwise bound.

\subsection{Rounding the original integer samples}
Choose $P$ with exterior supremum less than $1/4$, and set $H=(x-1)P$. Then $H(1,1)=0$ and $\norm{H}_{\infty,K_a}<1/2$. Choose a smooth cutoff $\chi$ equal to one on $K_a\cup\set{(1,1)}$ and supported where $|H|<\rho<1$. With $\norm{\cdot}_W$ denoting the sum of absolute Fourier coefficients, Sobolev control of this norm gives, for any integer $s>1$,
\begin{equation}\label{eq:wiener}
 \norm{\chi H^\ell}_W\leq C\ell^s\rho^{\ell-s}\longrightarrow0.
\end{equation}
The support of $\nu_X$ lies where $\chi=1$. The spectral isometry therefore identifies $H^\ell(T)X$ and $(\chi H^\ell)(T)X$ in $L^2$. The latter has an absolutely convergent pointwise convolution, bounded by $B\norm{\chi H^\ell}_W$. Choose $\ell$ so this bound is less than one. On the common probability-one event of boundedness and these countably many identities, $H^\ell(T)X$ is both integer-valued and strictly smaller than one in modulus, so it is zero. Positivity then gives
\[
 \int|H|^{2\ell}\,d\nu_X=0\quad\Longrightarrow\quad
 \int|H|^2\,d\nu_X=0.
\]
Stationarity and countability of the lattice imply $H(T)X_v=0$ simultaneously at every site. The auxiliary power can depend on $B$; the final polynomial $H$ was chosen before $B$ and the law. This proves Theorem~\ref{thm:existence}.

\subsection{Uniform directional reduction}\label{app:ideal}
We give the analytic proof of Theorem~\ref{thm:ideal}, including the all-stationary sufficiency needed later. Fix the common integer $H=\sum_{v\in E}h_vz^v$ and amplitude bound $B$. Put
\[
 s=\max(1,\lceil B\sum_v|h_v|\rceil),\qquad r=s!.
\]
The integer coprime-dilation lemma~\cite[Lemma 7]{KariSzabados} gives $H(T^n)X=0$ whenever $n$ is a positive integer coprime to $r$. The point of this choice is uniformity: for a prime $p>s$, the congruence $H(z)^p\equiv H(z^p)\pmod p$ makes the dilated residual divisible by $p$, while boundedness makes its magnitude less than $p$. Iterating over the prime factors proves the claim with the same $r$ for all laws in the class.

For every $z$ in the common support of the resulting spectral constraints,
\[
 \sum_{v\in E}h_vz^v(z^{rv})^j=0\qquad(j=0,1,\ldots).
\]
Group terms with equal bases $z^{rv}$. Vandermonde invertibility makes each group sum zero. Fix $v_0\in E$. Its group cannot contain just one term, so $z^{r(v-v_0)}=1$ for some $v\ne v_0$. Thus the common product
\begin{equation}\label{eq:directionalproduct}
 Q_0(z)=\prod_{v\in E\setminus\{v_0\}}(z^{r(v-v_0)}-1)
\end{equation}
vanishes on the uncentered spectral support. A monomial $H$ would instead force $X=0$ and is harmless. By \eqref{eq:energyidentity}, $Q_0$ annihilates all laws, with no ergodicity assumption. Removing multiplicities does not change its zero set or this spectral conclusion.

Write its squarefree part over a cyclotomic field as $G_0=\prod_j L_j$, with $L_j=z^{v_j}-\zeta_j$ and primitive $v_j$. Each $C_j=\{L_j=0\}$ is a rational torsion curve. For $g_j=G_0/L_j$, the finite-alphabet field $g_j(T)X$ has spectral support on $C_j$: every other curve is killed by a factor of $g_j$.

Suppose $C_j$ meets $B_\kappa$. Choose $w_j\in\Z^2$ with $\det(v_j,w_j)=\pm1$. The map $z\mapsto(z^{v_j},z^{w_j})$ is a torus automorphism, so $z\mapsto z^{w_j}$ restricts to a homeomorphism from $C_j$ to a circle. Choose a nonempty open arc $J_j$ whose inverse image on $C_j$ lies in $B_\kappa$ and avoids the identity. The uncentered spectral measure of the restriction of $g_j(T)X$ to a line in direction $w_j$ is the pushforward of $|g_j|^2\nu_X$ and gives no mass to $J_j$. Isolation of the curve is essential here: a gap need not survive an arbitrary projection.

Write $g_j=\sum_s a_{j,s}z^s$. Every value of the restricted process lies in the fixed finite complex alphabet
\[
 \mathscr A_j=\left\{\sum_s a_{j,s}n_s:
 n_s\in\Z,\ |n_s|\leq B\right\}\subset\C.
\]
The spectral-isometry argument of \cite[Theorem 1]{BSW}, applied to the uncentered autocorrelation measure, puts the Beurling spectrum of almost every realization inside $\T\setminus J_j$. The possible mean atom lies outside $J_j$, so centering the alphabet is unnecessary. The uniform Helson theorem applies to the fixed finite \emph{complex} alphabet $\mathscr A_j$ and gives a bound $M_j$ on possible periods depending only on $\mathscr A_j$ and $J_j$~\cite[Theorem 4 and its proof]{BSW}. Taking $N_j=\operatorname{lcm}(1,\ldots,M_j)$ gives one deterministic period for every law in the class. Stationarity and a countable intersection over line origins yield
\begin{equation}\label{eq:additionalperiod}
 (T^{N_jw_j}-1)g_j(T)X=0
\end{equation}
at every lattice site on a probability-one event. All coefficients in this finite identity lie in a fixed cyclotomic field, whereas each sample of $X$ is an integer. Applying the finitely many automorphisms of that field to the sample identity gives the conjugate identities on the same probability-one event. No Galois action on a spectral measure is assumed.

Away from intersections of the curves, \eqref{eq:additionalperiod} restricts $C_j$ to finitely many torsion points. Its conjugates do the same for every member of that conjugacy family. Distinct nonparallel rational torsion curves meet at finitely many torsion points; distinct parallel ones are disjoint. Thus any family with even one member meeting the hole contributes only a finite torsion remainder. The only curve families still carrying continuous spectrum are those all of whose primitive conjugates avoid the hole, precisely the factors of $F_\kappa$ in \eqref{eq:F}. Multiplication by $F_\kappa$ therefore leaves only a fixed finite set of torsion frequencies. Taking a common multiple of their orders proves uniform strong periodicity of $Y=F_\kappa(T)X$.

\subsection{Necessity and sufficiency of the residual zeros}
For completeness, the ternary-word assertion in \eqref{eq:word} follows directly. Distinct subsets of the primes dividing $m$ give distinct sums of $m/p$ modulo $m$: reducing a putative equality modulo the full power of one prime dividing $m$ isolates its membership. Hence all coefficients are $0$ or $\pm1$. At $t=\zeta_m^k$, the product is nonzero exactly when no prime dividing $m$ divides $k$. The mean is zero and every primitive Fourier coefficient is nonzero. The random translates \eqref{eq:orbitlaw} are lawful whenever their full orbit avoids the hole. Their spectral weights at all orbit points are positive. A complex universal annihilator must therefore vanish at each of these points; no conjugation of its coefficients is required.

To test an admissible curve family, complete a primitive lattice vector $v$ to a basis $(v,w)$ and let
\[
 X_{nv+\ell w}=f_m(n+U_\ell),\qquad
 (U_\ell)_{\ell\in\Z}\text{ independent and uniform modulo }m.
\]
This is a stationary ternary field. Its spectral measure has positive Haar density on each primitive curve $z^v=\zeta_m^u$. A periodizer cannot leave any such continuous spectral mass, so it must vanish identically on every one of those curves. Laurent divisibility gives $F_\kappa\mid P$ for every universal periodizer. Combined with the preceding sufficiency, this proves \eqref{eq:perideal}.

Now let $P=F_\kappa Q$ with $Q$ zero on the identity and $\mathcal E_\kappa$. The integer field $Y=F_\kappa(T)X$ is periodic on a fixed finite torus. On each realization its finite Fourier coefficients are algebraic combinations of integers. If a nonidentity character lies in the spectral hole, the expected squared modulus of its coefficient is zero, so that coefficient is zero almost surely. Conjugating this finite identity kills its entire rational Galois orbit. Therefore every surviving nonidentity frequency has a full orbit avoiding the hole. Frequencies where $F_\kappa$ vanishes have already been removed. The uncentered spectrum of $Y$ is consequently supported on $\set{(1,1)}\cup\mathcal E_\kappa$, and $Q(T)Y=0$ by \eqref{eq:energyidentity}.

Conversely, constants force $P(1,1)=0$, curve laws force $F_\kappa\mid P$, and the primitive-orbit laws force $Q=0$ on $\mathcal E_\kappa$. This proves the two-sided universal criterion. To justify the middle expression in \eqref{eq:annideal}, torsion points are dense on each curve $z^v=\zeta_m^u$: in the unimodular coordinates $(z^v,z^w)$, let the second coordinate range over roots of unity. Every conjugate of such a point remains in the same complete primitive cyclotomic curve family. If that family avoids $B_\kappa$, all these points belong to $\mathcal T_\kappa$. A Laurent polynomial vanishing on $\mathcal T_\kappa$ therefore vanishes identically on every admissible curve, and is divisible by $F_\kappa$. Since $F_\kappa$ is nonzero at the identity and on $\mathcal E_\kappa$, division leaves exactly the residual vanishing conditions. Hence
\[
 I(\{(1,1)\}\cup\mathcal T_\kappa)
 =F_\kappa I(\{(1,1)\}\cup\mathcal E_\kappa).
\]
This completes all equalities in \eqref{eq:annideal}. The argument does not require strong periodicity of the source or approximation by periodic sources.

\section{An all-order arithmetic classification}\label{app:classification}
The main radius proof uses a complete list of orbits avoiding $B_{9/10}$ and not killed by $G=FD$. We give the finite reduction before stating the output of its exhaustive computation. This order is crucial: a direct scan through a convenient point order cannot prove completeness.

The reduction has two steps. A function that is nonpositive on the allowed spectral region, but has positive Fourier coefficients, forces an admissible orbit to have a sufficiently negative nonconstant character average. The Ramanujan-sum formula converts this into a character of bounded order. Fixing that character puts the point on a rational curve; the remaining conjugates form a transverse arithmetic progression. A coprimality-gap bound then prevents this progression from avoiding the hole at arbitrarily high total order. The finite search therefore begins only after an all-order bound has been proved.

\subsection{A positive Fourier separator}
For principal angles outside $B_{9/10}$,
\[
 \cos\theta_1+\cos\theta_2\leq1+\cos(9/10)<13/8.
\]
Radial contraction reduces the first inequality to the circle; there it follows, for example, from convexity of $t\mapsto\cos\sqrt t$ on the relevant interval. The strict second inequality follows from the alternating cosine series. Therefore
\begin{equation}\label{eq:separator}
 h(\theta)=(\cos\theta_1+\cos\theta_2-13/8)
             (1+\cos\theta_1)^7(1+\cos\theta_2)^7
\end{equation}
is nonpositive outside the ball. Put $g_k=2^{-7}\binom{14}{7+k}$ for $|k|\leq7$, and $g_k=0$ otherwise. Its Fourier coefficients are exactly
\[
 \widehat h(a,b)=\tfrac12(g_{a-1}+g_{a+1})g_b+
 \tfrac12(g_{b-1}+g_{b+1})g_a-\tfrac{13}{8}g_ag_b.
\]
All $285$ nonzero coefficients are positive. On the interior, $(g_{k-1}+g_{k+1})/(2g_k)\geq7/8$; edge positivity is immediate. Exact summation gives
\begin{equation}\label{eq:separatorratio}
 \frac{\sum_{k\ne0}\widehat h(k)}{\widehat h(0)}
 =\frac{4132957}{61347}<68.
\end{equation}

For a torsion point $z$, if $z^k$ has order $n$, averaging $z^{uk}$ over unit multipliers $u$ gives the Ramanujan average $\mu(n)/\varphi(n)$. This follows from surjectivity of the unit-group map to $(\Z/n\Z)^\times$ and equal-sized fibers. If the complete orbit avoids the ball, its $h$-average is nonpositive. By \eqref{eq:separatorratio}, at least one nonzero supported character has
\begin{equation}\label{eq:shortcharacter}
 \mu(n)=-1,\qquad \varphi(n)\leq66.
\end{equation}
This use of short characters is consistent with the torsion-orbit/equidistribution framework of McMullen and Dimitrov--Habegger~\cite{McMullen,DimitrovHabegger}; the explicit separator and rational bounds are the finite certificate used here.

The orders in \eqref{eq:shortcharacter} are squarefree with an odd number of prime factors. All prime factors are at most $67$, and five distinct primes already give totient at least $480$. Enumerating one or three primes yields exactly
\[
\begin{gathered}
2,3,5,7,11,13,17,19,23,29,30,31,37,41,42,43,47,53,59,61,66,67,\\
70,78,102,105,110,114,130,138,154,170,174,186.
\end{gathered}
\]
Write the supported character as $k=\ell v$ with $v$ primitive and $1\leq\ell\leq8$. If $z^v$ has order $d$, then $d/\gcd(d,\ell)=n$. Exclude the zeros of $G$, whose factors are exactly $\Phi_d(z^v)$ with $d^2\norm{v}_2^2\leq50$. Modulo signed coordinate permutations, this leaves $1397$ strip types $(v,d)$, all with $d\leq1488$.

\subsection{A transverse bound before enumeration}
Normalize $v=(a,b)$ and choose $w=(r_0,s_0)$ with $as_0-br_0=1$. By a Galois conjugation take $z^v=e^{2\pi i/d}$. If the point has total order $m=dq$, its other character is $z^w=e^{2\pi i c/m}$ with $\gcd(c,q)=1$. The stabilizer of the first character acts by unit multipliers $1+dj$ and gives a $q$-point transverse grid, with one forbidden residue modulo each prime dividing $q$ but not $d$. After reindexing, its allowed residues are a translate of the integers coprime to
\[
 r=\prod_{p\mid q,\ p\nmid d}p.
\]
Set $s=a^2+b^2$. A transverse open interval inside the ball has normalized circle length
\begin{equation}\label{eq:Delta}
 \Delta_{v,d}=\frac{2}{\sqrt{s}}
       \sqrt{\left(\frac9{20\pi}\right)^2-\frac1{d^2s}}.
\end{equation}
The bound $\pi<22/7$ gives
\begin{equation}\label{eq:Deltalower}
 \Delta_{v,d}^2>
 \frac{3969d^2s-193600}{48400d^2s^2}
 \geq\frac{3197}{8179600}>\frac1{51^2}.
\end{equation}
The middle minimum is checked over the finite $1397$ types and occurs at $v=(3,2),d=2$.

Inclusion--exclusion bounds the error in counting integers coprime to $r$ in an interval by $2^{\omega(r)}$. Avoidance of the interval therefore implies
\[
 q\Delta_{v,d}\leq\prod_{p\mid r}\frac{2p}{p-1}.
\]
For $p\geq11$, $2p/(p-1)\leq p^{1/3}$. The remaining primes $2,3,5,7$ give a constant whose cube is $4900/3$. Since $r\leq q$,
\begin{equation}\label{eq:qbound}
 q^2\Delta_{v,d}^3\leq4900/3,
 \qquad q\leq14719,
 \qquad m\leq21901872.
\end{equation}
These bounds precede the exhaustive search and cover composite and prime-power point orders.

Let $J(r)$ be the largest cyclic gap between consecutive residues coprime to $r$, with $J(1)=1$. A stronger safe necessary test is
\begin{equation}\label{eq:gapsieve}
 q^2(3969d^2s-193600)\leq48400d^2s^2J(r)^2.
\end{equation}
All inequalities are exact integers; equality is retained. Of $20562443$ type/order pairs, $53785$ survive, with $q\leq330$ and $m\leq22110$. The $8949$ needed gap entries are independently checked by direct greatest-common-divisor enumeration. A forged $J(30)=1$ is rejected.

\subsection{Complete orbit representatives and exact comparisons}
For each surviving $(v,d,q)$, classify the transverse coordinates by $g=\gcd(c,dq)$. Necessarily $g\mid d$ and $\gcd(g,q)=1$. Put $h=d/g$. For each unit residue $t_0$ modulo $h$, choose a unit lift $t$ modulo $hq$ and set $c=gt$. Unit-group surjectivity and the Chinese remainder theorem show that these are complete representatives under the stabilizer. Returning to the original coordinates gives
\begin{equation}\label{eq:representative}
 (A,B)=(s_0q-bc,-r_0q+ac)\pmod{dq}.
\end{equation}
The cases $h=1$ and $q=1$ are included.

For a point of order $m$, a factor $\Phi_n(z^v)$ vanishes precisely when
\begin{equation}\label{eq:factortest}
 m/\gcd(m,v_1A+v_2B)=n.
\end{equation}
For each nonexcluded point, compute
\begin{equation}\label{eq:clearance}
 c(m,A,B)=\min_{u\in(\Z/m\Z)^\times}
 \frac{\sqrt{\langle uA\rangle_m^2+\langle uB\rangle_m^2}}{m},
\end{equation}
where $\langle t\rangle_m=\min(t\bmod m,m-t\bmod m)$. Its angular orbit clearance is $2\pi c(m,A,B)$. Rational brackets on $\pi$, proved by Machin's formula and alternating arctangent series, decide comparison with $0.9$. The primary bounds are $103993/33102<\pi<104348/33215$; a separate enumerator uses $3.141592653<\pi<3.141592654$. An undecided comparison aborts; none occurred. Intermediate arithmetic uses a checked finite range before fixed-width $128$-bit products are used.

The primary enumeration visits $3259102$ stabilizer representatives. A second algorithm instead enumerates $58715412$ raw transverse residues and marks the stabilizer orbits, using a separate complement and the other $\pi$ bracket. They produce the same $98$ classes under Galois action and signed coordinate permutations. Expanding only the latter symmetry gives $350$ Galois orbits and $10464$ points; the maximum order is $210$. A direct enumeration through order $400$, without the short-character or strip sieve, checks $17800295$ primitive pairs and agrees. This last calculation is a cross-check, not the all-order proof.

\subsection{The complete unit-hole exceptional set}
For \eqref{eq:E1counts}, the same method uses $F$, radius $1$, and separator
\[
 (\cos\theta_1+\cos\theta_2-37/24)(1+\cos\theta_1)^7(1+\cos\theta_2)^7.
\]
Its nonconstant/constant Fourier ratio is $4110649/83655<50$, so the short-character totient bound is $48$. There are $1067$ strip types with $d\leq1104$. The rational transverse bound is
\[
 \Delta^2>\frac{49d^2s-1936}{484d^2s^2}\geq\frac3{24200}>\frac1{90^2}.
\]
It yields $q\leq34506$ and the pre-sieve total-order bound $38094624$. The cyclic-gap sieve retains $36881$ strips, with $q\leq435,m\leq15510$. The two enumerators visit $1710875$ stabilizer representatives and $27315964$ raw transverse residues, respectively, and agree on $173$ symmetry classes. Their expansion gives exactly the $636$ Galois orbits in \eqref{eq:E1counts}. At $(m,A,B)=(340,1,57)$ the minimum squared centered residue norm is $2930$, verifying attainment of the maximum order.

This unit-hole classification is retained both as a description of the full ideal and for the width-$195$ coefficient witness. The width-$121$ radius proof can instead use the complete $G$-residual list above; a global completeness assertion for the earlier $F$-residual list is not needed for its lower obstructions.

\section{Finite interpolation certificates and radius endpoints}\label{app:ranks}
\subsection{Forcing the additional factors}
After dividing a width-at-most-$121$ candidate by $F$, the quotient has coordinate widths at most $94$. On a primitive coset $z^{(a,b)}=\zeta_n$, substituting a Laurent parametrization gives a univariate polynomial of width at most $|b|W_x+|a|W_y$. The complete test lists contain the following numbers of distinct points \emph{on each primitive coset}, all with clearance at least $\delta$. Points already killed by earlier factors are removed before the next row. The counts exceed the current restricted width and force all twelve factors of $D$.
\begin{center}\small
\begin{tabular}{rrrrrrrr}
\toprule
$(a,b;n)$ & Count & Width & & $(a,b;n)$ & Count & Width\\\midrule
$(3,1;2)$ &1696&376&&$(1,1;5)$&166&160\\
$(1,3;2)$ &1696&366&&$(1,-1;5)$&166&152\\
$(3,-1;2)$&1696&360&&$(2,1;3)$&222&216\\
$(1,-3;2)$&1696&350&&$(1,2;3)$&222&206\\
$(1,0;7)$&114&86&&$(2,-1;3)$&222&198\\
$(0,1;7)$&108&80&&$(1,-2;3)$&222&188\\\bottomrule
\end{tabular}
\end{center}
The row order is down the left half, then down the right half. For $1\leq\kappa\leq\delta$, $F_\kappa=F_1$, since $\delta<\pi/3$ and no relevant cyclotomic threshold is crossed. For smaller holes, the unit-hole factors remain necessary by monotonicity. By~\eqref{eq:F}, the four $m=2$ factors with directions $(3,\pm1),(1,\pm3)$ belong to $F_\kappa$ exactly for $\kappa\leq\pi/\sqrt{10}$. The unrestricted periodizer ideal changes across this threshold. All four factors already occur in $D$, so the bounded-box reduction to $G=FD$ holds throughout the radius interval.

\subsection{Matrices over integers, not sampled complex numbers}
Let $(m,a,b)$ represent a residual orbit. Substitute $x=t^a,y=t^b$ into a residual basis element, reduce exponents modulo $m$, and take the exact remainder modulo $\Phi_m(t)$. Each coefficient of that remainder is an integer linear constraint. Vanishing of all remainder coefficients is equivalent to vanishing at every primitive root, hence the full orbit. Stacking these rows gives the rational constraint system; its kernel over $\C$ is obtained by scalar extension. The row labels and column orders are stored in the certificates.

For width $120$, reversal in a degree-$59$ coordinate gives an even or odd expression of the form $x^{29}(x+1)A(u_1)$ or $x^{29}(x-1)A(u_1)$, respectively, with $\deg A\leq29$. None of the prefactors vanish on the selected residual points. Reversals preserve the point set, so each projected sector must separately satisfy the same $900$-column evaluation system. Its full rank excludes every sector, rather than just a symmetric ansatz. A separate direct application to the actual ternary words gives an $8380$-row constraint matrix of rank $900$ modulo $1013$.

At width $121$, centered reversal produces
\[
 H=A(u_1,u_2)+(x-x^{-1})B(u_1,u_2)+(y-y^{-1})C(u_1,u_2)
       +(x-x^{-1})(y-y^{-1})D_0(u_1,u_2),
\]
with degree bounds $(30,30)$, $(29,30)$, $(30,29)$, and $(29,29)$. The notation $D_0$ here denotes a sector coefficient, not the factor product $D$. The mixed and odd sectors have full column ranks $930,930,900$ without an identity row. The even--even sector needs $H(1,1)=0$, i.e. $A(2,2)=0$, because $G(1,1)\ne0$. At the unit hole it has $3661$ rows, $961$ columns, and rank $938$. Stored pivot rows give a nonsingular $938$-minor modulo $1009$. The $23$ exact kernel vectors give the matching upper rank bound over $\Q$. Their exchange symmetry proves the symmetry claim for the entire kernel.

\subsection{The radius restrictions}
All residual points of clearance at least a radius remain constraints at equality. For the complete $G$-residual set, squared clearance divided by $4\pi^2$ is a rational number. The four displayed thresholds have exactly
\begin{equation}\label{eq:rationalthresholds}
 \frac{\gamma^2}{4\pi^2}=\frac{34}{1369},\quad
 \frac{\alpha^2}{4\pi^2}=\frac{61}{2450},\quad
 \frac{\beta^2}{4\pi^2}=\frac{41}{1600},\quad
 \frac{\delta^2}{4\pi^2}=\frac{625}{24336}.
\end{equation}
Thus the staircase's boundary decisions require only rational comparisons after classification.

At $\beta$, the residual constraints consist of $3776$ points, or $472$ free inversion/exchange orbits. Above $\beta$, $(40,4,5)$ and $(40,5,4)$ leave. Through $\delta$ there are $144$ nonidentity Galois orbits, giving $3744$ points in $468$ free inversion/exchange orbits. The identity is separate. The even matrix then has $3643$ rows and rank $934$, checked at both $1009$ and $1013$ and in reversed row order. Its nullity is at most $27$. Exchange-symmetric polynomials have $496$ coordinates and at most $468+1$ point/identity constraints over $\C$, so the nullity is at least $27$. Galois stability of the rational constraint system gives a rational kernel of that dimension. No assumption of rationality of individual point coordinates is needed. The saved $\delta$ certificate gives ranks $900$ and $930$ for the $(29,29)$ and $(29,30)$ column blocks modulo both $1009$ and $1013$, with pivots excluding the identity row. Coordinate exchange gives rank $930$ for $(30,29)$.

For shrinking radii, $\cV_\kappa\subseteq\cV_1$. In the supplied $23$-basis, the $(70,1,11)$ orbit has constraint rank $12$. Its $11$-dimensional nullspace satisfies all rows for clearance strictly greater than $\gamma$. Adding the $(37,1,8)$ orbit gives total rank $23$. Both cyclotomic and direct-word constructions reproduce ranks $12$ and $23$ at three primes. The corresponding expanded $11$-space witness and the exact failure words at the two boundary orbits are included in the data. This proves the lower plateaux and their endpoint assignments. The same full-rank odd-sector and smaller-coordinate systems force both widths to be $121$ on every nonzero displayed plateau.

\section{Integer lattice, full-filter metric, and exact enumeration}\label{app:lattice}
\subsection{Saturation rather than denominator clearing}
Let $K_\Q\subset\Q^{496}$ be the exchange-symmetric rational kernel. The supplied integer matrix $V$ has $23$ rows spanning $K_\Q$. Its rows satisfy all $1417$ distinct symmetric interpolation equations, including the identity row. Three $23\times23$ column submatrices $V_{J_i}$ have determinants $d_i$, with supplied integers $b_i$ satisfying
\begin{equation}\label{eq:bezout}
 b_1d_1+b_2d_2+b_3d_3=1.
\end{equation}
Embed $\operatorname{adj}(V_{J_i})$ in the corresponding rows of a $496\times23$ matrix $W_i$. Then $VW_i=d_iI$, and $W=\sum b_iW_i$ is an integer right inverse of $V$. If an integer row vector $h$ lies in $K_\Q$, write $h=qV$ with $q\in\Q^{23}$; then $q=hW\in\Z^{23}$. Thus the rows of $V$ are a basis of the saturated lattice $K_\Q\cap\Z^{496}$.

This lattice is the correct one for full integer filters. The factor $G$ is primitive with integer coefficients, so the multivariate Gauss lemma shows that a rational residual yielding integer coefficients after multiplication by $G$ is itself integral. Moreover, an inversion- and exchange-symmetric Laurent polynomial with integer coefficients has integer coordinates in the symmetric $C_iC_j$ basis. The normalization in \eqref{eq:normalizedR} then identifies this saturated residual lattice with $\cL_1$.

The denominator-cleared earlier rational basis instead spans a proper sublattice of index with $3201$ decimal digits. It is not used for energy minimization. As a negative control, doubling one row of $V$ produces an index-two lattice: its maximal-minor greatest common divisor becomes $2$, and it loses the true minimum-energy vector.

\subsection{Exact coefficient values and metric}
Expand each full basis filter $R_i$ with integer convolution, and form the Gram matrix $K$ in \eqref{eq:gram}. The union of their supports has exactly $14184$ sites. Positive definiteness is checked by rational $LDL^{\mathsf T}$ factorization. The exact first two distinct nonzero energies are
\begin{align}
 E_*&=769084593668890692372277356162394850167364608,\label{eq:Emin}\\
 E_2&=863320799401478770381460012038429294420283840.\label{eq:Esecond}
\end{align}
The supplied lattice basis is ordered so that these are attained by the first and second coordinate vectors, respectively. This is a property certified after enumeration, not a reason to assume a reduced basis vector is shortest.

\begin{table}[ht]
\caption{Actual full-filter coefficients at the unit hole. Both width-$121$ witnesses have content one and zero coefficient sum. The wider witness is not claimed optimal for either height or energy.}\label{tab:coefficients}
\centering\small
\begin{tabular}{lrrr}
\toprule
 & Minimum energy $R_*$ & Smaller-height witness $R_h$ & Wider $FQ_{45}$\\\midrule
Coordinate widths & $(121,121)$ & $(121,121)$ & $(195,195)$\\
Nonzero coefficients & $14184$ & $14184$ & $30788$\\
Height & $1201808163484664495676$ & $960404559276274526553$ & $76430369300650687$\\
Coefficient $\ell^1$ norm & $1787074116390231329677600$ & $2197217584695292238857968$ & See coefficient file\\
Energy & $E_*$ & $E_h$ & $E_{195}$ (not optimized)\\\bottomrule
\end{tabular}
\end{table}
The height witness has energy $E_h=1027342357301340319428173594422473340811389760$. A direct summation of the retained wider-filter coefficients, recalculated during the present review, gives
\[
 E_{195}=4382095757963869438858781143700683496.
\]
Thus $E_*/E_{195}\approx1.7551\times10^8$. This is a diagnostic comparison of the supplied witnesses, with no assertion of an energy optimum at width $195$ or at unrestricted width. The exact lower height bound in \eqref{eq:heightbounds} uses the common support union, not the $122^2$ enclosing box. The width-$121$ files use triples $[s_1,s_2,p_s]$ with arbitrary-precision integer coefficients. The wider-filter file uses objects with \texttt{exponent} and \texttt{coefficient} fields; the supplied export utility reads both formats. For the two width-$121$ witnesses the exponents are already in $[0,121]^2$. The width-$195$ witness retains ranges $[0,195]\times[-77,118]$; multiplication by $y^{77}$ puts it in its ordinary nonnegative box.

\subsection{Finite shortest-vector enumeration}
For $a\in\Z^{23}$, $E(\sum_i a_iR_i)=a^{\mathsf T}Ka$. A rational triangular factorization expresses this as a sum of positive rational multiples of squared affine coordinates. This is the classical bounded-ellipsoid enumeration principle described by Fincke and Pohst~\cite[Section 2]{FinckePohst}. At each level, the remaining energy budget gives a finite interval for the next integer coordinate. Interval bounds and endpoint tests here are exact; branches are discarded only when the rational partial energy already exceeds the prescribed bound. A zero or negative diagonal would fail the positive-definiteness check rather than be silently accepted.

Enumeration through $E_2$ finds precisely $\pm e_1$ and $\pm e_2$, with energies \eqref{eq:Emin} and \eqref{eq:Esecond}. A second implementation reverses the coordinate order and does not use the first implementation's sign reduction. It finds the same four signed vectors. An enumeration below $E_*$ is empty, and small positive-definite Gram matrices are checked against exhaustive boxes as implementation controls. Stored node counts, traces, and exact outputs make this a finite auditable calculation. It remains outside Lean coverage.

The observation-noise threshold can also be recorded exactly:
\begin{equation}\label{eq:etafraction}
 \frac{E_2-E_*}{E_2+E_*}
 =\frac{1472440714571688718893478998063038191451863}
        {25506334266724522855527146378137877259182007}.
\end{equation}
The interval $(\alpha,\beta]$ and the shape sandwich preserve the entire normalized integer lattice, so they preserve this energy calculation without a new shortest-vector run.

\section{Certificate and source conventions}\label{app:certificates}
The coefficient data, literal orbit lists, pivot selections, and saturation integers are too long to typeset usefully. They are mathematical support data, not unspecified search inputs. Table~\ref{tab:data} identifies their locations relative to the review package. Every native computation directory is copied unchanged. Publication replays write to separate directories, and an outer SHA-256 manifest covers the delivered files. The proof text above states the finite bounds and exact tests that turn the data into certificates.

\begin{table}[ht]
\caption{Principal machine-readable witnesses and reproduction entry points. The native stage labels identify provenance only; they do not organize the scientific argument.}\label{tab:data}
\small\centering
\begin{tabularx}{\textwidth}{@{}p{0.26\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule Claim or object & Path under the review package\\\midrule
Complete unit-hole exceptional set & \texttt{computations/DRE8/results/complete\_exceptional\_orbits.json}\\
Wider filter and its $45$ factors & \texttt{computations/DRE8/results/R\_coefficients.json}; factor table in the native report\\
Unit-hole exact ranks and $23$ rational vectors & \texttt{computations/DRE9/results/rank\_certificate.json}; \texttt{inputs/} in the same directory\\
Saturated integer basis and B\'ezout certificate & \texttt{computations/DRE10/inputs/INTEGER\_BASIS.json} and \texttt{SATURATION\_CERTIFICATE.json}\\
Energy/height witnesses and Gram matrix & \texttt{computations/DRE10/results/R\_energy\_coefficients.json}, \texttt{R\_height\_coefficients.json}, \texttt{gram\_matrix.json}\\
Exact shortest-vector traces & \texttt{computations/DRE10/results/energy\_enumeration.json} and \texttt{energy\_enumeration\_crosscheck.json}\\
Complete radius residual set & \texttt{computations/DRE11/results/complete\_residual\_set.json}\\
Upper ranks, lower staircase, boundary controls & \texttt{computations/DRE11/results/upper\_support\_and\_ranks.json}, \texttt{lower\_staircase.json}, \texttt{boundary\_controls.json}\\
Lower-plateau coefficient witness & \texttt{computations/DRE11/results/lower\_plateau\_annihilator.json}\\
Current accepted formal source and receipts & \texttt{verification/accepted\_Lean/}; scope in \texttt{verification/LEAN\_INTAKE.md}\\
Publication replay and editorial audit & \texttt{checks/publication\_replays/}; \texttt{notes/CLAIM\_EVIDENCE\_MAP.md}\\\bottomrule
\end{tabularx}
\end{table}

\paragraph{Historical evidence and the present revision.}
The accepted formal record binds $19$ canonical modules to a saved-source, zero-reuse cold run with $19/19$ passes under Lean $4.35.0$-rc4. Its $267$ axiom outputs use only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Sources, configuration, logs, and source bindings are supplied unchanged. No Lean compiler was run for this revision. The saved configuration contains local dependency paths, so a portable clean-machine formal build remains a release task.

During the original manuscript preparation, the unchanged programs for the unit-hole classification, width-space, integer-energy, and radius-staircase results were rerun: all $15$, $10$, $12$, and $15$ generated files, respectively, matched the supplied outputs byte-for-byte. These are historical implementation replays. The current assessment records its separate targeted checks and literature comparisons; it does not relabel the earlier runs as new independent verification. Earlier scoped manifest corrections remain documented in the original lineage. The exact theorem names below delimit the accepted formal endpoint.

The accepted central declaration is
\begin{center}\small\texttt{C144IntrinsicTorusGap.intrinsic\_centered\_gap\_common\_annihilator}.\end{center}
The literal complex factor-cover declarations include
\begin{center}\small
\begin{tabular}{l}
\texttt{C144DRE8Complex.Q\_reported\_eq\_zero},\\
\texttt{C144DRE8Complex.Q\_identity\_eq\_zero},\\
\texttt{C144DRE8Complex.F1\_reported\_ne\_zero}.
\end{tabular}
\end{center}
These names delimit the accepted statements; the presence of an auxiliary module is not evidence that an additional scientific theorem was formalized.

\clearpage
\section{Coefficient illustrations}\label{app:coefficient-plots}
\begin{center}
\begin{minipage}{0.98\textwidth}
\centering\includegraphics[width=\textwidth]{figures/coefficient_maps.pdf}
\captionsetup{hypcap=false}
\captionof{figure}{Magnitude patterns of the supplied normalized integer coefficients in the $122\times122$ box: the minimum-energy filter (left) and the smaller-height witness (right). Colors show $\log_{10}(1+|a_{ij}|)$; zero coefficients are white. The exact integers and their source hashes are retained alongside the figure code. The right-hand filter supplies a height upper bound; the minimum height remains open. The plots illustrate retained witnesses and do not replace the lattice certificates.}\label{fig:coefficients}
\end{minipage}
\end{center}

\clearpage

\end{document}